\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\mathcal T}
\newcommand{\LL}{\mathcal L}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[Fossil counts and past censuses]{What a fossil count or a past census adds\\ to a tree of survivors}
\author{Chris Ozols}
\date{December 31, 2026}

\begin{document}

\begin{abstract}
What can one bit about a family's past add to the tree of its living members? Start with one founder of known state and age $T>0$. Lineages evolve
independently in a known finite state space. They split into two of their
own state, die or switch states at rates depending on age and state. On $[0,T]$ splitting
rates are positive and $C^1$. Death and switching rates are continuous and
nonnegative. Switches positive throughout connect every ordered pair by
a path. We use exact laws of dated, randomly ordered trees with error-free
tip states.

Sample living lineages independently with unknown state-dependent probabilities in
$(0,1]$. Given the history, fossils occur on all branches by independent
nondestructive Poisson processes, independent of sampling, at a shared unknown
positive continuous rate for each state and age. The tree and the bit
saying whether there were at least two undated, unplaced fossils identify
all rates and sampling probabilities. Condition on one to four sampled tips,
keeping relative frequencies. For any known finite set of counts with maximum
$K\ge1$, the membership bit suffices with sizes one through $2K+2$.
A threshold of one fossil can fail even with all sizes.

With complete sampling, census each family at one observed age drawn
independently of the whole family from a common law on $(0,T)$ with
full support. Record without error whether exactly one lineage in total was alive. The joint law of tree, age and bit given survival identifies all demographic rates.
Fix the conditional tree law and founder survival probability. Given a
nonempty tree, we classify joint laws of lost counts at finitely many
interior ages avoiding its splits. For a nonempty schedule there is
a survival cutoff. At or below it, the probability of exceeding any fixed
targets together can approach one. Above it, counts at the oldest census
are uniformly tight over compatible histories. The likelihood results
were proved in Lean~4. AI systems found the questions and proofs.
\end{abstract}

\maketitle
\section{Introduction}

A lineage may die out before any of its members can be sampled today.
It may still have left a fossil, or been counted in a census. We study how
little of either record suffices to distinguish histories that give exactly the
same trees of living descendants.

Even for one state, many histories give the same tree law given survival
\cite{LP}. Our earlier paper \cite{O} recovered the rates seen on a multitype
survivor tree and bounded expected losses. For one state Truman et al.\
\cite{Tr} proved identification with fossils on the tree. Goel \cite{G}
recovered rates from unplaced fossil dates without a tree. Here the dates
we keep are those of the splits in the living tree. A split close to the present lets us separate
fossil counts that have been grouped together. In a census, even families
with just one living member supply a separate probability for each tip state.

\subsection*{Model and observations}
Start with one founder of known state $o$ in a known finite state set $I$
at a known age $T>0$. Age decreases from $T$ to zero. Lineages evolve
independently. A history specifies their rates as functions of age and state.
In state $i$ the rates are $\lambda_i$ for binary splitting,
$\mu_i$ for death and $q_{ij}$ for switching to $j\ne i$.
Both daughters start in $i$. On $[0,T]$ the $\lambda_i$ are positive and
$C^1$, and $\mu_i,q_{ij}$ are continuous and nonnegative. The directed
edges $i\to j$ with $q_{ij}>0$ throughout this closed interval form a
strongly connected graph. We use only off-diagonal switching rates.
Write $(Qf)_i=\sum_{j\ne i}q_{ij}(f_j-f_i)$. Vector products, powers and
quotients are componentwise unless a matrix acts. Write $\one$ for the
all-ones vector. A prime denotes an age
derivative, one-sided at an endpoint. These conventions hold throughout.

At age zero sample each lineage independently with probability $\rho_i\in(0,1]$
in state $i$. A lineage is visible if it has a sampled descendant, counting
itself at zero. Otherwise it is lost. Retain only the visible tree, suppressing
vertices with just one visible daughter. Include the stem from the founder.
Order the two daughters at each visible split by an independent fair coin.
Observe every split age and the exact state of each tip, with no other state
data. A tip has age zero. Each split is strictly older than both child roots.
The root of a nonempty tree $\Tr$ has age $r(\Tr)<T$. Incomparable splits
may tie. We use counting measure on ordered shapes and tip states and Lebesgue
measure on admissible split ages. Densities always mean the continuous
versions, including when we condition on a particular tree.

Write $E_i(t)$ for the chance of no sampled descendant starting at $(t,i)$.
Put
\begin{equation}\label{seen}
 s=1-E,\qquad w=E/s,\qquad b=\lambda s,\qquad a_{ij}=q_{ij}s_j/s_i\quad(j\ne i).
\end{equation}
Thus $s(0)=\rho$. The chance of no event followed by sampling is positive,
so $s>0$. We call $w$ the loss odds. Write $A$ for the operator formed like $Q$ from $a$.
The rates seen on the visible tree are $b,a$. We verify this below.

\subsection*{Fossils}
Conditional on the entire demographic history, record independent Poisson
processes on all lineages, independently of present sampling. Recording
does not change the family. The rate $\psi_i(t)$ is continuous and strictly
positive on $[0,T]$ for every $i$, identical for visible and lost lineages in
that state. Let $N$ be the total, excluding present samples. The bit refers
to the same founder as the tree. We keep no fossil dates, states or placements.

\begin{theorem}\label{fossil}
In this fossil experiment compare two histories with the same $I,o,T$.
\begin{enumerate}
\item[(a)] For the bit $N\ge2$, the joint law of tree and bit conditional on
one through four sampled tips determines $\rho,E,\psi,\lambda,\mu,q$ on
their full domains.
\item[(b)] For any known finite $S\subset\{0,1,\ldots\}$ with $K=\max S\ge1$,
the bit $N\in S$ suffices with sizes one through $2K+2$.
In both assertions, if the ordinary densities and the joint densities with
answer yes for every such tree in one history are a common positive multiple
of those in the other, that multiple is one.
\item[(c)] For the bit $N\ge1$ and any $I,o$, there is a family indexed by
$[0,1]$ with $T=1$, $\rho_i=1$, $s_i(1)=1/2$, $\mu_i>0$ and $q_{ij}=1$
for $i\ne j$. All ordinary and zero-fossil densities agree at every size.
In every state $\lambda_i(1/2)$ and $\mu_i(0)$ increase strictly with the
index and $\psi_i(1/2)$ decreases strictly.
\end{enumerate}
\end{theorem}

The size restriction keeps the relative frequencies of the sizes. Equality of
the conditional laws gives the stated proportionality, with the ratio of the
inclusion probabilities. Continuity gives pointwise equality from equality
almost everywhere on each open age domain. Subtraction from the ordinary
density permits either answer to stand for yes.

\subsection*{Censuses}
In the census experiment, sampling is complete, $\rho=\one$,
and no fossils are used. Survival means that the founder has living descendants.
Let $p=s_o(T)$ and $c=(1-p)/p$. The \emph{conditional tree law} is the law
given survival. Call histories \emph{compatible} if they have the same conditional
tree law and the same $p$, equivalently the same empty mass and the same
unconditional densities. Always keep $I,o,T$ fixed.

For $0\le x\le t\le T$ let $\Phi_{t,x}(v)$ denote the solution at $t$ of
\begin{equation}\label{flow}
 y'=F(t,y):=Ay-by(1+y),\qquad y(x)=v\ge0.
\end{equation}
Write $g_x(v)=[\Phi_{T,x}(v)]_o$. Let $U(t,x)$ propagate columns by
$f'=(A-\diag b)f$ from $x$ to $t$. The matrix $U(x,0)$ gives the probabilities
of a single tip, by initial and final state, given survival from age $x$.

\begin{theorem}\label{yes}
Assume complete sampling. In addition to the conditional tree law, take
the probabilities $R_j(x)$, given survival, of a singleton tree of tip state
$j$ and exactly one lineage in total alive at age $0<x<T$. The census
includes all lost lineages without error.
\begin{enumerate}
\item[(a)] These probabilities determine $w(x)$ without knowing $p$. As a row,
\[
 R(x)=\nabla g_x(w(x))\,U(x,0).
\]
With $u=w(x)$ the gradient has strictly positive entries. For some $C>0$
and all $v\ge0$,
\[
 0\le g_x(u)+\nabla g_x(u)(v-u)-g_x(v)\le C\|v-u\|_\infty^2,
\]
with strict lower inequality for $v\ne u$.
\item[(b)] Let one observed age per family be independent of the complete
family, with a common probability law concentrated on $(0,T)$ giving
positive mass to every open subinterval. If two histories have the same conditional
tree law and the same $R_j(x)$ for all $j$ almost everywhere under the
age law, they agree in $w,E$ and all demographic rates on $[0,T]$.
\end{enumerate}
\end{theorem}

For a schedule $0=x_0<x_1<\cdots<x_k<T$ consider the numbers $L_{ji}$ of lost
lineages in state $i$ at $x_j$, $1\le j\le k$. We allow $k=0$ unless
specified. An admissible tree is nonempty with no split at a census age.
In the next theorem counts are conditional on the indicated tree.

\begin{theorem}\label{family}
Under complete sampling fix a compatibility class and a schedule as above.
\begin{enumerate}
\item[(a)] Two histories in the class give the same joint laws of $(L_{ji})$
on every admissible tree if and only if their $w(x_j)$ agree at every census.
Each tuple $v_0=0,v_1,\ldots,v_k$ gives exactly one such family of laws
realized by a single history with $w(x_j)=v_j$ if and only if
\begin{equation}\label{test}
 \begin{gathered}
 v_{j+1}=\Phi_{x_{j+1},x_j}(v_j)\quad\text{or}\quad
 v_{j+1}>\Phi_{x_{j+1},x_j}(v_j)\ \text{in every state}\quad(0\le j<k),\\
 g_{x_k}(v_k)\le c .
 \end{gathered}
\end{equation}
Test in order, so every input to $\Phi$ is nonnegative. Uniqueness concerns
the laws. Several histories may realize them.
\item[(b)] Fix an admissible tree and let $k\ge1$. Put
$H_x=\lim_{M\to\infty}g_x(M\one)$ for $0<x<T$.
If $c\ge H_{x_k}$, equivalently $p\le1/(1+H_{x_k})$, then for every array of nonnegative integer targets $n_{ji}$
and every $\eps>0$ there is one compatible history with
\[
 \sum_{j=1}^k\sum_i\Prob(L_{ji}\le n_{ji}\mid\Tr)<\eps.
\]
The probability that all counts strictly exceed their targets is greater
than $1-\eps$, both for the joint law and for any coupling with those
failure probabilities.
\item[(c)] If $c<H_x$, for any fixed admissible tree at the single census
$x$ and any $\eps>0$ there is an integer $n$ such that
$\Prob(L_{1i}>n\mid\Tr)<\eps$ in every state and every compatible history.
\end{enumerate}
\end{theorem}

\subsection*{Related observations}
Legried and Terhorst \cite{LT1,LT2} obtain identifiability under restrictions
on the rates, first for piecewise constants and then for piecewise polynomials.
Dragomir, Allman and Rhodes \cite{DAR} prove generic identifiability up to
permutation for a multitype pure-birth model without observed types in a
large-tree limit. The hidden states studied by Tarasov and Uyeda \cite{TU}
can create additional ambiguities. Here every type can be read at a sampled tip.

A fossil can carry several kinds of information. Heath et al.\ \cite{He}
integrate over uncertain attachments using fossil ages. Lim et al.\
\cite{Lim} correct the enumeration of attachments. Gavryushkina et al.\
\cite{Gav} allow sampled ancestors, while Beaulieu and O'Meara \cite{BO}
model the absence of such samples. Stadler et al.\
\cite{Ra} treat presence or absence by species and time interval.
Barido-Sottani and Morlon \cite{BM} include fossils in a multitype tree.
The occurrence likelihoods in \cite{Gu,And} use unplaced but dated samples.
Andr\'eoletti, Quintero and Morlon \cite{AQM} allow rates to vary along branches.
Goel \cite[Theorem~1]{G} uses pairs of fossil dates and a bit about the
number of sampled \emph{living} species, allowing distinct recording rates
on visible and hidden branches. Dieselhorst and Stadler \cite{DS} recover
rates using hidden birth counts along branches.

Related questions arise in epidemic models. Louca et al.\ \cite{LM} study
which transmission and sampling histories give the same observations.
Featherstone et al.\ \cite{Fea} use cases with no sequence, and Zarebski
et al.\ \cite{Za} include counts at scheduled times. Integrated population
size and first detection have a longer history \cite{Pu,TB}.

For past population sizes, Bokma et al.\ \cite{Bok} give distributions along
a branch. Manceau et al.\ \cite{Ma} derive the distribution given a tree and
occurrences in a homogeneous model. Vaughan and Stadler \cite{VS} sample
multitype trajectories by particle filtering. Here we vary the history
over a whole class with the same survivor observations.

\subsection*{Limits of the result}
These are results about exact laws. They give no sample size or stability
guarantee and make no claim about real data sets. We give sufficient size bounds. Minimality, separate recording rates for
visible and lost branches, and conditioning separately at each tree size
are outside the result. The census laws count
lineages at finitely many ages and do not recover their relationships.
The bound in Theorem~\ref{family}(c) may depend on the tree and the age.

\section{Tree and count densities}

We give the likelihood details since we will use values at specified trees
and limits at the boundary of the age domain. These recursions are short
extensions of the sampling equations in \cite{St,Cel} and the tree equations
in \cite{O}. Write $D_i(t)$ for the ordinary density of a given tree starting
from $(t,i)$. The empty and branch equations are
\begin{equation}\label{raw}
 \begin{aligned}
 E'&=\mu-(\lambda+\mu)E+\lambda E^2+QE, & E(0)&=1-\rho,\\
 D'&=QD+(2\lambda E-\lambda-\mu)D .
 \end{aligned}
\end{equation}
Start a tip $j$ at $\rho_j e_j$, with $e_j$ the coordinate column.
At a split use $\lambda D_lD_r$, with $l,r$ denoting the daughters.

We allow a pulse at $0\le h<T$. Each lost lineage in state $i$ there
contributes an integer $m_i\ge0$. On the older part $(h,T]$ all lineages record as in the
fossil model, now allowing any continuous nonnegative $\psi$ on $[0,T]$.
Use a variable $z\in[0,1]$ for the total count. Write $P_z,D_z$ for
the corresponding empty and tree generating functions before conditioning.
At $h$ start component $i$ of $P_z$ with $E_i(h)z^{m_i}$, taking $0^0=1$.
If $r(\Tr)\le h$, start $D_z$ at $h$ with $D(h)$. For an older root
use the split rule with the two generating functions. Propagate by
\begin{equation}\label{mark}
 \begin{aligned}
 P'&=\mu-(\lambda+\mu)P+\lambda P^2+QP-(1-z)\psi P,\\
 D_z'&=QD_z+(2\lambda P-\lambda-\mu-(1-z)\psi)D_z.
 \end{aligned}
\end{equation}
Here $P=P_z$. At a split exactly at $h$ the tree is already assembled.
Products act on counts by convolution and multiplication by $z$ adds one.

\begin{theorem}\label{exist}
Under the sampling assumptions of the model, \eqref{raw} has unique
solutions on $[0,T]$ for $E$ and on $[r(\Tr),T]$ for each nonempty tree.
We have $0\le E<1$ and $D\ge0$, with $D>0$ strictly above the root.
The sum of singleton columns over tip states is at most $s$.
With the pulse and recording assumptions above, the coefficient equations
of \eqref{mark} have unique solutions on $[h,T]$ and
$[\max\{h,r(\Tr)\},T]$, respectively. They are nonnegative and sum over
counts to $E$ and $D$, respectively. The zero-count tree column is strictly
positive above its starting age.
\end{theorem}

\begin{proof}
All rates are bounded. With a common upper bound $\Omega$ for the total event
rate per lineage, the number of events is dominated by the number of births
in a pure birth process of rates $n\Omega$ starting at one. Indeed after $n-1$
events at most $n$ lineages remain. The dominating process stopped at size
$M$ has mean at most $e^{\Omega T}$ by the mean differential inequality, so the
chance it reaches $M$ is at most $e^{\Omega T}/M$. The deterministic pulse is finite
as well.

Condition on the first event toward the present. Over a short initial
interval of length $\delta$ the probability of two or more events is
$O(\delta^2)$ by this domination. Death contributes $1$ to the empty
weight, a split gives the product of two independent empty weights, a switch
replaces the initial state and a record gives the factor $z$. These terms
give the first equation of \eqref{mark} and, at $z=1$, that of \eqref{raw}
on the older interval. The same calculation without marks applies down to zero.
Equivalently one integrates the first event density, its rate times the
probability of no previous event, and includes the event-free term. This integral equation gives continuity
and then the displayed derivatives. The initial conditions give exactly the
pulse weights. Local Lipschitz uniqueness applies on the entire interval of
existence, which the probabilities supply.

For a nonempty tree, follow its stem down to its first visible split or tip.
At a split on the open stem either daughter may be empty. Summing the two
possibilities gives $2\lambda P$ times the continuing column. At the prescribed
visible split both daughters are visible. Its density factor is $\lambda$,
since the two independent daughters already have the specified order in
law. These rules give the second equations and the stated inputs.

More explicitly, on a stem in state $i$ the factor for no event from age
$t$ to $u\le t$ is
$\exp(-\int_u^t(\lambda_i+\mu_i+\sum_{j\ne i}q_{ij}+\psi_i)(v)\,dv)$.
Insert at each intervening event a factor $q_{ij}$ for a switch,
$2\lambda_i P_i$ for a split with an empty daughter, or $z\psi_i$ for
a record. Integrate over ordered event ages and sum over states.
For the ordinary equation omit recording. With bounded input the terms
with $n$ events, summed over choices, are bounded by a constant times
$(C T)^n/n!$ for some $C$, since $P_i\le1$. This expansion exhausts
the possibilities by nonexplosion. It gives the density by induction on the
tree and solves the linear equation by separating the first event.
It also proves continuity in the split ages, up to ties from within each
region with fixed pulse order. The coefficients are nonnegative, and summing
them by monotone convergence sets $z=1$. The singleton events are disjoint
subevents of having a sample, giving their bound.

For clarity, equality of coefficients in the integral equations follows by
absolute convergence for $|z|<1$. Each coefficient is continuous by its
integral equation, hence satisfies the differential equation. At degree
zero the empty equation is locally Lipschitz. At each higher degree the
only terms of $P^2$ involving that degree are twice the constant coefficient
times the current one. The resulting linear equations give uniqueness in
order, also for the tree columns by induction on the daughters.

We use the following positivity fact repeatedly. For a linear system with
continuous diagonal and switching off-diagonals as in the model, the
propagator is nonnegative and is strictly positive over every positive
length. Add a large scalar matrix to make all entries nonnegative. In the
iterated integral expansion, a path of everywhere positive edges gives a
positive term for each pair, and the identity handles equal states.
Undoing the shift multiplies by a positive scalar. This applies to $D$
and the zero coefficient of $D_z$. At each split the daughters have
already propagated over positive lengths. At a tip, or at the pulse
for an assembled tree, the input is nonnegative and nonzero. This gives
both strict assertions.
\end{proof}

\subsection*{The rates seen after sampling}
Dividing by $s$ gives the forward representation of Celentano et al.\
\cite[Theorem~1]{Cel} in this model. The inverse formulas below are from
\cite[Theorem~1]{O} with the initial condition changed for incomplete
sampling. Indeed
\[
 s'=(\lambda-\mu)s-\lambda s^2+Qs,\qquad
 Q(sf)-fQs=sAf.
\]
Thus $D/s$ propagates by $U$, starts at $e_j$ and uses $b$ at splits.
Its founder entry is the density given at least one sample. Substitution of
$s=1/(1+w)$ gives
\begin{equation}\label{invert}
 \rho=s(0),\quad \lambda=b(1+w),\quad
 q_{ij}=a_{ij}\frac{1+w_j}{1+w_i},\quad
 \mu=\frac{w'-F(t,w)}{1+w}.
\end{equation}
Conversely keep $b,a$ fixed. Any nonnegative $C^1$ vector $w$ with
$w'\ge F(t,w)$ defines valid rates by \eqref{invert}. In particular $b$ is
positive $C^1$ and switching preserves the positive edges. Substitution gives
the survival equation with the right initial value, so uniqueness recovers
the specified odds. Complete sampling amounts to $w(0)=0$.

\section{Proof of Theorem~\ref{fossil}}

\subsection*{The information at a common split age}
Use $h=0$, $m_i=0$ in \eqref{mark}. Set
\[
 d_z=(E-P_z)/s,\qquad C_z=2b d_z+(1-z)\psi .
\]
Subtract the empty equations and divide by $s$, then divide the tree equation
by $s$ as above. This gives
\begin{equation}\label{tilt}
 \begin{aligned}
 d_z'&=F(t,d_z)+(1-z)\psi(w-d_z),& d_z(0)&=0,\\
 f'&=(A-\diag(b+C_z))f, & f&=D_z/s .
 \end{aligned}
\end{equation}
Here $d_z(0)$ denotes the value at age zero. The tip and split rules for $f$ are unchanged. Denote the branch propagator
by $U_z(t,u)$ and put
\[
 V_z(t)=\diag(b(t))U_z(t,0),\qquad J_z=V_z' V_z^{-1}.
\]
Subscript $1$ means ordinary, so $U_1=U$. Subscript $0$ means no fossils.
Propagators are invertible by linear uniqueness in both directions.
All coefficient calculations at zero can be made modulo $z^{K+1}$.
The finite coefficient equations have continuous coefficients in age.
Their solutions are $C^1$ there, and propagation over a shrinking edge tends
to the identity coefficient by coefficient. This follows by integrating
the finite linear system. In particular the limits below require no derivatives
of the recording rate.

Allow each history one unknown positive scale $\eta$ multiplying its
densities conditional on having a sample. It is common to all sizes and both
answers. Explicitly, if the raw densities in the first history equal $m$
times those in the second, take the scales $s_o(T)$ and $m\tilde s_o(T)$,
respectively, where the tilde denotes the second history. For a specified
tree write $P_{\Tr}(z)=\eta f_o(T)$. For any series $P$ write
$I_S(P)=\sum_{k\in S}[z^k]P(z)$, where $[z^k]$ extracts a coefficient.
We know $P_{\Tr}(1)$ and $I_S(P_{\Tr})$ for all allowed trees.

Fix $0<t<T$. Let the splits of an ordered tree approach $t$ in ancestral
order. Each of $n$ tips supplies a column of $U_z(t,0)$ and the $n-1$
splits supply $b^{n-1}$. Thus the limiting array is
\begin{equation}\label{array}
 \eta\sum_i h_{z,i}v_{z,i}^{\otimes n},\qquad
 v_{z,i}=\text{row }i\text{ of }V_z(t),\qquad
 h_{z,i}=\frac{[e_o^\top U_z(T,t)]_i}{b_i(t)} .
\end{equation}
This includes $n=1$ by composition. The weights are positive for $0\le z\le1$.
These limits are taken on the continuous versions of the densities, before
or after coefficient extraction.

We recall the pair and triple argument of \cite[Section~3]{O}. The same
limit of two split ages occurs in Goel's work on clonal tracing
\cite[Section~4]{GC}. The matrix identity is the usual one for mixtures
\cite[Lemmas~1 and~2]{AHK}, related to Chang's reconstruction on a fixed
tree \cite{Ch}. Given arrays of orders two and three with the same positive
weights $h_i$ and rows of an invertible $V$, contract the last index
against $u$. Then
\[
 M_2=V^\top\diag(h)V,\qquad
 M_2^{-1}M_3(\cdot,\cdot,u)=V^{-1}\diag(Vu)V .
\]
Choose $u$ outside the finitely many hyperplanes where two entries of $Vu$
agree. On the resulting one-dimensional eigenspaces the matrices for
$u=e_j$ read off the entries of each row together. The unordered rows for
all $t$ have a unique continuous labeling from $V_z(0)=\diag b(0)$.
Indeed rows cannot coincide, so a matching permutation is locally constant.

Apply this first at $z=1$. Incomplete sampling leaves the normalized tip
inputs unchanged and the common scale cancels. These are the only changes
to the ordinary reconstruction of \cite{O}. Differentiating $V_1$ gives
\begin{equation}\label{baseline}
 b'=J_1 b+b^2,\qquad b(0)=V_1(0)\one,\qquad
 a_{ij}=(J_1)_{ij}b_j/b_i\quad(i\ne j).
\end{equation}
Indeed $J_1=\diag(b'/b)+\diag(b)(A-\diag b)\diag(b)^{-1}$.
Initial value uniqueness gives $b$, then $a$, and the singleton row
$\eta e_o^\top U(T,0)$ gives $\eta$. This proves also that the conditional
tree law alone determines $b,a$ for the census experiment.

\subsection*{A split close to the present}
In a tree with a chosen tip $j$, replace that tip by two tips of state $j$
splitting at age $u$ close to zero. This substitutes for $e_j$ the column
\[
 y_z(u)=V_z(u)^{-1}(V_z(u)e_j)^2.
\]
Indeed propagation to $u$ must give $b(u)(U_z(u,0)e_j)^2$. This identity
also holds for truncated series since the constant matrix is invertible.
At zero $y_z(0)=b_j(0)e_j$ and
$V_z'(0)-V_1'(0)=-(1-z)\diag(\psi(0))V_1(0)$.
Differentiating $V_z y_z=(V_z e_j)^2$ gives
\begin{equation}\label{operation}
 y_z'(0)=y_1'(0)-(1-z)b_j(0)\psi_j(0)e_j .
\end{equation}
Indeed the change in the derivative of the square is
$-2(1-z)b_j(0)^2\psi_j(0)e_j$. The change in $V_z'(0)y_z(0)$ is half
this, and division by $V_z(0)$ gives the formula.

The tree expression is multilinear in the tip columns. Evaluate the bit
density with $y_1'(0)$ at this tip by linear combination over relabelings.
Subtract the right age derivative of the bit density after replacement
and divide by $b_j(0)$. By \eqref{operation} this operation, denoted by
$T_j$, produces $I_S((1-z)\psi_j(0)P_{\Tr})$ and costs one extra tip.
On distinct original tips the operations compose by multilinearity.
The mixed derivatives differentiate separate $C^1$ inputs once each.
We use the refined trees before taking common-age limits.

Fix $j$ and choose a tree of $K+1$ tips all in state $j$. Write
$\alpha=\psi_j(0)$ and $p_l=[z^l]P_{\Tr}$. Applying $X-T_j$ once at each
tip gives the observable polynomial
\begin{equation}\label{root}
 I_S((X-\alpha+\alpha z)^{K+1}P_{\Tr})
 =\sum_{k\in S}\sum_{l=0}^k \binom{K+1}{l}
       \alpha^l(X-\alpha)^{K+1-l}p_{k-l}.
\end{equation}
It vanishes at $\alpha$ and is positive for $X>\alpha$ by nonnegativity
and the term $k=l=K$, since $p_0>0$ by Theorem~\ref{exist}.
The largest real root therefore gives $\psi_j(0)$ for each $j$.
For example, with $S=\{0,1\}$ this polynomial is
$(X-\alpha)^2(p_0+p_1)+2\alpha(X-\alpha)p_0$.
Each of the two original tips has been replaced by a pair.

For $K\le n\le K+2$ apply $1-T_j/\psi_j(0)$ at $K$ distinct tips, using
their respective states. The answer $I_S(z^KP_{\Tr})=p_0$ isolates the
zero-fossil density. In \eqref{array} take $K-1$ fixed tips of a common
state $j$ and two or three free tips. The resulting pair and triple have
the same positive weights $\eta h_{0,i}(v_{0,i})_j^{K-1}$. Thus they give
$V_0$. Both this step and \eqref{root} use at most $2K+2$ tips.

\subsection*{The coefficient of one fossil}
We know $U_0(t,0)$ from $V_0$ and $b$, hence $U_0(T,t)$ by composition
and all $h_{0,i}$. By linear combinations of \eqref{array} we know
\[
 I_S\left(\eta\sum_i h_{z,i}P(v_{z,i})\right)
\]
for every polynomial $P$ of degree at most $2K+2$ with no constant term.
This is a moment functional involving values and derivatives, as in
\cite{BY,Mou}. With the nodes known, the next step is elementary Hermite
interpolation, also covered by the degree bound in \cite[Theorem~5.3]{NT}.
Here is a direct construction.
Define the dual linear forms by $\ell_i(v_{0,l})=\delta_{il}$. For a
coordinate $j$ use
\[
 P(X)=\ell_i(X)^{K+1}\big(X_j-(v_{0,i})_j\big)^K.
\]
At each other row this vanishes through degree $K$ in $z$. At row $i$
only degree $K$ contributes, giving
$\eta h_{0,i}([z](v_{z,i})_j)^K$, where $[z]=[z^1]$.
The required root is positive. In fact $-[z]C_z=\psi+2b[z]P_z/s>0$
by nonnegativity of the empty count coefficients.
Variation of constants gives
\[
 [z]U_z(t,0)=\int_0^t U_0(t,u)\diag(-[z]C_z(u))U_0(u,0)\,du>0
\]
entrywise. This removes any sign ambiguity for even $K$ and gives $[z]V_z$.

\subsection*{Separating recording from death}
Since $J_z=J_1-\diag C_z$, we know $C_0$ and $[z]C_z$.
Indeed $[z]J_z=(([z]V_z)'-J_0[z]V_z)V_0^{-1}$.
Put $u=\psi/(2b)$, $G_z=C_z/(2b)=d_z+(1-z)u$ and
$\LL f=f'-Af+bf$. Completing the square in \eqref{tilt} gives
\[
 \LL d_z+bG_z^2=(1-z)\psi w+(1-z)^2bu^2.
\]
Put $G_*=[z]G_z$. Adding the constant and linear
coefficients cancels $\psi w$ and gives
\begin{equation}\label{eliminate}
 bu^2=-\LL(G_0+G_*)-b(G_0^2+2G_0G_*).
\end{equation}
Only $G_0+G_*=d_0+[z]d_z$ needs an age derivative. Thus continuity of
$\psi$ suffices. Take the positive root for $u$. Then $\psi=2bu$,
$d_0=G_0-u$ and
\[
 w=d_0+\frac{\LL d_0+bd_0^2}{\psi}.
\]
Equation~\eqref{invert} identifies all remaining parameters. Continuity
supplies endpoint values. In particular the two probabilities of having at least one sample now
agree, so equality of the scales $\eta$ makes the original
multiplier one. This proves (b), and (a) follows with $S=\{0,1\}$.

\subsection*{Proof of (c)}
Set $T=1$, $b_i=1$ and $a_{ij}=1$ for $j\ne i$. Use the following scalar
functions in every state, with $\varepsilon_0$ the family index divided by $1000$. Take
\[
 \phi=t^2(1-t)^2,\quad D_* = t^2/5+\varepsilon_0\phi,\quad
 \psi=4/5-2\varepsilon_0\phi,\quad \chi=D_*'+D_*+D_*^2,\quad w=D_*+\chi/\psi .
\]
Here $0\le\phi\le1$. Since $\phi'=2t(1-t)(1-2t)$ and $t(1-t)\le1/4$,
we have $|\phi'|\le1/2\le4$. Expansion gives $|\phi''|\le26$.
Thus $D_*''\ge0.374$, $0\le D_*'\le0.404$ since $D_*'(0)=0$,
$0\le D_*\le0.201$ and $\psi\ge0.798$. Hence $0\le\chi<1$ and
$\chi'\ge0.374$. The numerator $\chi'\psi-\chi\psi'$ is at least
$0.374\cdot0.798-0.008>0$, so $w'>0$. We have $w(0)=0$ and
$w(1)=1/5+(16/25)/(4/5)=1$. Formula~\eqref{invert} gives complete
sampling, unit switching, positive death rates and the stated survival.

By construction $D_*'=-D_*(1+D_*)+\psi(w-D_*)$, so uniqueness in
\eqref{tilt} gives $d_0=D_*$. Now $C_0=2t^2/5+4/5$ is independent of
$\varepsilon_0$. Both tree systems and their founder normalizations agree. At $1/2$,
$\phi=1/16$ and $\phi'=0$, so $D_*$ and $\chi$ increase strictly with $\varepsilon_0$
while $\psi$ decreases. Thus $\lambda=1+w$ increases there. Finally
$\mu(0)=w'(0)=(2/5+2\varepsilon_0)/(4/5)$ increases strictly.
\hfill$\square$

\section{The joint distribution at census ages}

Return to complete sampling. At census $j$ give each lost lineage in
state $i$ weight $z_{ji}\in[0,1]$. Use $P^z$ for the empty probability
weighted by the product of these factors and $D^z$ for the corresponding
tree density. Thus the weight of an array $n$ is $\prod_{j,i}z_{ji}^{n_{ji}}$.
Start with $P^z(0)=0$. Use \eqref{raw} with $P^z,D^z$ in
place of $E,D$ between censuses. At $x_j$ replace $P_i^z$ by $z_{ji}P_i^z$,
leaving visible columns continuous. Keep the ordinary split and tip rules.
Superscripts $-$ and $+$ at a census mean the younger and older limits.

The next formulas follow by adding weights to the branching recursion
\cite{Cel}. In one state Goel \cite[Lemma~2.2]{G} describes the independent
immigration of hidden branches given the tree. See also \cite[Theorem~2.1]{DS}
on branchwise hidden births. We give the multitype calculation explicitly.

\begin{theorem}\label{joint}
For complete sampling, any finite schedule and any admissible tree, the
following hold, including for the empty schedule.
\begin{enumerate}
\item[(a)] The weighted equations have unique solutions on their successive
closed intervals, with $0\le P^z\le E$, $0\le D^z\le D$ and $D^z>0$ above
the root. Set $d=(E-P^z)/s$. It is the unique solution starting at zero
that follows \eqref{flow} between censuses and satisfies
\begin{equation}\label{jump}
 d_i(x_j^+)=(1-z_{ji})w_i(x_j)+z_{ji}d_i(x_j^-).
\end{equation}
The column $f^z=D^z/s$ is the unique continuous solution of the first-switch
equations \eqref{firstswitch} below with tip $e_j$ for state $j$ and split
factor $b$.
\item[(b)] There is a unique probability mass on the arrays of nonnegative
integer counts with generating function
\begin{equation}\label{pgf}
 \frac{D_o^z(T)}{D_o(T)}=\frac{f_o^z(T)}{D_o(T)/p}
 =\E_{\Tr}\exp\left(-\int_0^T 2\sum_i b_i(t)S_i(t)d_i(t)\,dt\right).
\end{equation}
Here $S_i(t)$ counts visible branches in state $i$ under the single
path probability defined below, common to all schedules and weights.
Each marginal agrees with the corresponding pulse of Theorem~\ref{exist}
after division by $D_o(T)$. For an extinct founder family, if $c>0$,
the unique joint mass instead has generating function
$P_o^z(T)/E_o(T)=1-d_o(T)/c$.
\item[(c)] For one age $x$, one probability distribution of a finite vector
$\Lambda>0$ works for every history with the same conditional tree law,
even if $p$ varies. Given $\Lambda$, use independent Poisson counts of
means $w_i(x)\Lambda_i$. Their mixture gives the conditional count law
on $\Tr$. The mixing law may depend on $o,T,\Tr,x$ and the seen rates.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of (a) and (b)]
For an empty subtree its ancestor at a census is lost, giving the factor
$z_{ji}$. A visible stem receives no factor. Thus the first-event argument
of Theorem~\ref{exist} applies on each interval with the indicated updates.
More explicitly, every term of the expansion there now has a monomial
for each choice of the counts in the empty subtrees. Multiplying the series
adds their counts. All coefficients are nonnegative and summing at unit
weights restores the ordinary equations. This gives both upper bounds and,
after division, probability masses even at a fixed tree. For the empty
probability the same assertions follow directly by taking the expectation
over the finite family. Power series coefficients on the open unit cube
are unique by repeated one-variable uniqueness. For no censuses the sole
array has mass one. Setting all but $z_{ji}$ to one gives exactly the pulse
at $x_j$ with $m_l=\one_{\{l=i\}}$ and $\psi=0$, proving the marginal claim.
Interval uniqueness and strict positivity of the tree column follow as in
Theorem~\ref{exist}.

Subtraction and division as in \eqref{tilt} give \eqref{flow},
\eqref{jump} and $(f^z)'=(A-\diag(b(1+2d)))f^z$. This proves uniqueness
for $d$ by local Lipschitz continuity. Division by $E_o(T)$ gives the
extinction formula. Write
\[
 \Gamma_i(u,t)=\exp\left(-\int_u^t
 \left[b_i(1+2d_i)+\sum_{l\ne i}a_{il}\right]\,dr\right),
\]
where all rates and $d$ in the integral are evaluated at $r$.
For $u\le t$ on an edge within one interval the integrating factor gives
\begin{equation}\label{firstswitch}
 f_i^z(t)=\Gamma_i(u,t)f_i^z(u)+
 \int_u^t \Gamma_i(v,t)\sum_{l\ne i}a_{il}(v)f_l^z(v)\,dv .
\end{equation}
Differentiating recovers the linear equation, hence uniqueness.

Here is the path measure in \eqref{pgf}. Give the finite state space its
discrete $\sigma$-field. On each edge, including the stem, use a sequence of
$n\ge0$ ages in $(0,T)$ and destination states. For each $n$ use Lebesgue
measure times counting measure discounted by $C^{-n}$, $C=1+2T|I|$.
Sum over $n$ and take the product over edges. This reference measure is
finite since $\sum_n(T|I|/C)^n<\infty$.
Start at $o$ and pass the state to both daughters. Give weight zero to
switches outside the open edge, ages not strictly decreasing along it,
unchanged states at a switch or incorrect tip states. Otherwise multiply
\begin{itemize}
\item $\Gamma_i(u,t)$ with $d=0$ for each constant segment $(u,t]$ in state $i$,
\item $C a_{il}(v)$ for each switch $i\to l$ at $v$, and
\item $b_i(v)$ for each visible split at $v$ in state $i$.
\end{itemize}
These measurable nonnegative factors give a density $W$. Iteration of
\eqref{firstswitch} with $d=0$ integrates exactly these products, since the
discounts cancel. For $n$ switches the simplex volume is at most $T^n/n!$
and the sum of products of rates is bounded by a constant to the $n$th
power. Thus the expansion converges and its iterative remainder tends to
zero for bounded columns. Induction over the splits gives
$\int W=D_o(T)/p>0$. Normalizing gives a probability assigning full
mass to $W>0$. Using $d$ in the segment factors multiplies $W$ by the
exponential in \eqref{pgf}, splitting the integral at each census. This
factor is bounded by one, and the same expansion now integrates to $f_o^z(T)$
before normalization. This proves \eqref{pgf}.
\end{proof}

\section{What the census determines}

\begin{proof}[Proof of Theorem~\ref{yes}]
For nonnegative initial data, \eqref{flow} stays nonnegative and exists to
$T$. Indeed along a local solution it is a linear system with diagonal
killing $b(1+y)$ and switching $A$, so positivity applies. At a maximum
coordinate the switching term is nonpositive, so the maximum cannot
increase. Differences of two trajectories $y,\tilde y$ propagate by
$A-\diag(b(1+y+\tilde y))$. Positivity gives comparison. The same maximum argument for the
absolute difference gives contraction in the supremum norm. Indeed a
finite maximum of $C^1$ functions is locally Lipschitz, and wherever
differentiable its derivative equals that of any maximizing function.
For absolute values take the maximum over both signs.

Take $u=w(x)$ and $y(t)=\Phi_{t,x}(u)$. Write $\Pi(t,r)$ for the propagator
of $A-\diag(b(1+2y))$ and $g=e_o^\top \Pi(T,x)>0$. On a singleton tree
there is one visible lineage at $x$. Exactly one in total means zero lost,
so set all weights there to zero. Then $d$ is zero below $x$ and equals
$y$ above it. Theorem~\ref{joint}(a) gives $R(x)=gU(x,0)$.

For $v\ge0$ set $\Delta(t)=\Phi_{t,x}(v)-y(t)$. The equation for $\Delta$
has linear part as for $\Pi$ and remainder $-b\Delta^2$. Therefore
\[
 g_x(u)+g(v-u)-g_x(v)
 =\int_x^T e_o^\top \Pi(T,t)\big(b(t)\Delta(t)^2\big)\,dt .
\]
For $u\ne v$ the integral is strictly positive by continuity at $x$ and positivity of the row.
Contraction bounds it by $(T-x)\max_{t,i} b_i(t)\|v-u\|_\infty^2$ since
$\Pi$ also contracts. This proves the gradient assertion even at the boundary.
Non-strict concavity follows also from the ordered flow result of
\cite[Theorem~1]{KMS} applied to $r=-y$, whose field $Ar-br+br^2$ is convex in each
component and has nonnegative off-diagonal derivatives. The strict tangent
inequalities at two different points rule out equal gradients by addition.
Since $U$ is known by \eqref{baseline} and invertible, this proves (a).

In (b) independence gives the rows $R(x)$ as densities relative to the
age law. The full-measure set of agreement is dense by the support
assumption. Part (a) and continuity give equality of $w$ on $[0,T]$.
Now use \eqref{seen} and \eqref{invert}.
\end{proof}

\subsection*{Which odds are possible}
We recall the proof of the finite-age criterion in \cite[Theorem~3]{O}. By
\eqref{invert}, $w'=F(t,w)+u$ with continuous $u\ge0$. For a given initial
value the difference from the unforced solution obeys the linear difference
equation above with forcing $u$. Variation of constants makes every terminal
coordinate strictly larger if $u$ is nonzero anywhere on the interval.
This proves necessity of \eqref{test}.

Set $x_{k+1}=T$. On $[x_j,x_{j+1}]$ let $Y_0$ be the unforced trajectory from the prescribed start.
To reach an endpoint strictly larger in every coordinate than $Y_0(x_{j+1})$, solve
backward from that endpoint without forcing on a short final interval.
Write the resulting solution as $Y_0+\Delta Y$, where $\Delta Y>0$ there. Follow $Y_0$ up to
$x_{j+1}-\delta$ and then use $w=Y_0+\theta\Delta Y$, with
$\theta(r)=\sin^2(\pi(r-x_{j+1}+\delta)/(2\delta))$. Expansion gives
\[
 w_i'-F_i(r,w)=\Delta Y_i\big(\theta'-b_i\Delta Y_i\theta(1-\theta)\big).
\]
Since $\theta'=(\pi/\delta)\sqrt{\theta(1-\theta)}$ and $\Delta Y$ is bounded
on the original short interval, this is nonnegative for small $\delta$
and zero at both ends. Use no forcing for equality. At $T$ add
$c-g_{x_k}(v_k)$ to every coordinate of the unforced endpoint. This gives
the desired founder odds. The pieces join in $C^1$, so \eqref{invert}
realizes the tuple.

This proves Theorem~\ref{family}(a) once we check the correspondence with
laws. By \eqref{jump} and \eqref{pgf} only the scheduled odds enter besides
the fixed seen rates and tree. Conversely the laws on all singleton trees
give the chance of zero losses at each census on each singleton. Multiply
by its conditional tree probability to get $R_j(x)$ for that tip state.
Theorem~\ref{yes} recovers the tuple. Thus the classification follows directly
from the odds criterion and the census formulas.

\subsection*{Large initial odds}
We give the argument of \cite[Theorem~5]{O} for the common limit along the coordinate
axes, since it will also prove strict positivity in the Poisson mixture.
Put $\beta=\min_{i,t}b_i(t)>0$ and choose
$B\ge\max_{i,t}(b_i(t)+\sum_{l\ne i}a_{il}(t))$. For $r>x$ the maximum
of an unforced solution is at most $(e^{\beta(r-x)}-1)^{-1}$ by comparison
with $m'=-\beta m(1+m)$ started at the initial maximum. Hence $H_x$ exists
by order and is positive and finite.

Start at $Me_j$ and let $h(r)$ be the increasing limit for $r>x$ as
$M\to\infty$. Starting at any later time and using continuous dependence
shows that $h$ solves \eqref{flow} there. Since $y_i'\ge-B y_i(1+y_i)$,
scalar comparison gives $h_j(r)\ge (e^{B(r-x)}-1)^{-1}$. If $a_{ij}$ is
everywhere positive and $h_i$ were bounded near $x$, integrating
\[
 h_i'\ge a_{ij}h_j-Bh_i(1+h_i)
\]
from $x+\delta$ to a fixed nearby age would contradict divergence of the
first integral as $\delta\downarrow0$. Thus $h_i$ is unbounded near $x$.
Scalar comparison from a sequence of ages decreasing to $x$ with values
tending to infinity gives the same lower bound for $h_i$. Connectivity
propagates it to every state. Consequently for each finite $M$,
$h(T)\ge\Phi_{T,x+\delta}(M\one)$ for all small $\delta>0$. Let $\delta$
decrease to zero, then $M$ increase to infinity. The reverse bound follows
from $Me_j\le M\one$. We have proved
\begin{equation}\label{large}
 \lim_{M\to\infty}g_x(Me_j)=H_x,\qquad
 \int_x^T\min_i h_i(r)\,dr=\infty .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{joint}(c)]
Let $L(v)$ be the expectation in \eqref{pgf} with $d=0$ below $x$ and
$d(t)=\Phi_{t,x}(v)$ above it. This continuous function of $v\ge0$ depends
only on the stated data, by continuous dependence and bounded convergence.
Writing $z_i=z_{1i}$, the one-age generating function is $L(w(x)(1-z))$.

The mixture follows by the thinning argument behind Mecke's characterization
of Cox processes, as described in \cite{Raf}. A related construction for
multitype superprocesses with constant parameters is the immigration along a
branching tree in \cite{Fek}. For each integer $M\ge1$ use the auxiliary history
$w(t)=(Mt/x)\one$. It satisfies \eqref{invert} with nonnegative deaths
since $Aw=0$, and preserves the conditional tree law. Its count vector
divided by $M$ has Laplace transform at $u\ge0$
\[
 L\big(M(\one-e^{-u/M})\big)\longrightarrow L(u).
\]
For completeness, send each rescaled vector $Y$ to $e^{-Y}$ and take a
weakly convergent subsequence of laws on the compact cube $[0,1]^I$.
If $Z$ has the limit law, continuity of $\prod_i Z_i^{u_i}$ for fixed $u$
with $0^0=1$ gives expectation $L(u)$. Taking $u=\delta e_i$ and letting
$\delta\downarrow0$ gives $\Prob(Z_i>0)=L(0)=1$. Thus
$\Lambda=-\log Z$ is finite with transform $L$. Moreover $L(Me_i)\to0$
by \eqref{large}, since at least one visible branch crosses each interior
age and $b\ge\beta$. Apply monotone convergence to the integral and bounded
convergence to the exponential. Hence $\Prob(\Lambda_i=0)=0$ for every $i$.
Finally the product of the Poisson generating functions averaged over
$\Lambda$ is $L(w(x)(1-z))$. Uniqueness in (b) gives the claimed masses.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{family}(b) and (c)]
Choose $v_j=M\one$ at every census for $M>0$. The first test is strict
since $\Phi_{x_1,0}(0)=0$. The later tests are strict since the unforced
maximum strictly decreases from a positive value.
It passes the final test even when $c=H_{x_k}$, by monotonicity.
For each state and age the probability of missing its target tends to zero
by Theorem~\ref{joint}(c) and bounded convergence, since a Poisson variable
of mean $M\Lambda_i$ exceeds any fixed target with probability tending to
one for $\Lambda_i>0$. Sum over the finitely many pairs and use the union
bound. No coupling assumption is needed.

If $c<H_x$, choose a finite $R$ with $g_x(Re_i)>c$ for every $i$ by
\eqref{large}. Then $w_i(x)<R$ in every compatible history by comparison
and \eqref{test}. Each marginal is dominated by the corresponding mixture
with mean $R\Lambda_i$, by adding an independent Poisson increment given
$\Lambda$. These finitely many fixed distributions have tails tending to
zero. Take the largest of the required bounds.
\end{proof}

\section{Formal verification and provenance}

\subsection*{Lean}
The table lists the 23 theorems proved in Lean~4 (version 4.35.0) with
Mathlib in the namespace \texttt{LostRecords}. The proofs use only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
We refer to commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/13f00af30c266935ffee6e91908eb83b10a399e3}{\texttt{13f00af30c26}} at
\url{https://github.com/cozuya/coldharvest-lean-proofs}.

\begin{center}
\small
\begin{tabular}{@{}lp{0.76\linewidth}@{}}
\hline
Theorem & Lean names\\ \hline
\ref{fossil}(a)--(c) & \texttt{four\_tips}, \texttt{finite\_bit}, \texttt{first\_threshold}\\
\ref{yes}(a),(b) & \texttt{census\_gradient}, \texttt{census\_at\_age}, \texttt{census\_full\_support}\\
\ref{family}(a) & \texttt{joint\_family\_classification}\\
\ref{family}(b),(c) & \texttt{large\_counts}, \texttt{joint\_large\_counts}, \texttt{tight\_counts}\\
\ref{exist} & \texttt{sample\_empty\_exists}, \texttt{sample\_like\_exists},
\texttt{singleton\_bound}, \texttt{count\_empty\_exists}, \texttt{count\_like\_exists}\\
\ref{joint}(a) & \texttt{weighted\_empty\_exists}, \texttt{weighted\_like\_exists}, \texttt{census\_paths}\\
\ref{joint}(b) & \texttt{joint\_mass\_exists}, \texttt{joint\_marginals},
\texttt{census\_path\_measure}, \texttt{extinct\_mass\_exists}\\
\ref{joint}(c) & \texttt{one\_age\_mixture}\\ \hline
\end{tabular}
\end{center}

Lean starts from the likelihood equations. It does not formalize the
construction of the demographic process, the independence assumptions
or the derivation of densities from that process. Theorem~\ref{fossil}
uses pointwise proportionality and the complementary answers $N\le1$
and $N=0$ in (a) and (c). Theorem~\ref{yes} uses the tangent bound for
the gradient and assumes almost-everywhere equality of the rows in (b).
Lean compares conditional tree laws by equality of normalized densities.
Compatibility includes the empty mass. The name \texttt{census\_paths}
covers both the equations in (a) and the quotients in (b) of Theorem~\ref{joint}. Lean states marginal agreement
for every cumulative probability, and the mixture by its transform and
individual masses. The path construction assumes measurable singletons.
Equations without a founder or tree also allow an empty state set.

\subsection*{Use of AI}
Chris Ozols showed GPT-6.3 Astra (OpenAI) our earlier paper and its reviews
in ChatGPT and asked what lay beyond its scope. GPT-6.3 Astra posed the
questions studied here, found the results and wrote both drafts.
In separate sessions, GPT-6.3 Astra and Claude Opus 5.6 (Anthropic)
reviewed the drafts and searched for earlier work.

GPT-6.3 Astra wrote the formal statement and a detailed proof for it.
GPT-6.2 Sol (OpenAI) criticized the statement. In separate sessions
GPT-6.3 Astra and Claude Opus 5.6 compared the statement with the claims.
Claude Opus 5.5 wrote the Lean proofs of 12 of the 23 formal theorems.
GPT-6.3 Astra finished the other 11. GPT-6.3 Astra wrote the text of this
paper, and separate
sessions of GPT-6.3 Astra and Claude Opus 5.5 checked it.

Chris Ozols directed the work and submits the paper. No human authorship of
the mathematics is claimed. To our knowledge, no human expert has checked
the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{fossil}(a) on the second
threshold with four tips, Theorem~\ref{fossil}(b) on a finite count set with
$2K+2$ tips, or Theorem~\ref{fossil}(c) on the first threshold with
fixed founder survival in searches through December 31, 2026, but those searches were
not exhaustive. In (a) and (b) this assessment includes the multiplication
by a split near zero in \eqref{operation}, the largest-root calibration
in \eqref{root} with isolation of the zero count, and the elimination of
the recording rate in \eqref{eliminate}. Only abstracts were available to us to check for possible overlap
with the multitype and terminal-fossil models in \cite{BM,BO}.

\end{document}